\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[margin=2.2cm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\TD}{\mathrm{TD}}
\newcommand{\FD}{\mathrm{FD}}
\newcommand{\AD}{\mathrm{AD}}
\newcommand{\WCT}{W_{\mathrm{CT}}}
\newcommand{\Wand}{W_{\mathrm{and}}}
\newcommand{\AND}{\mathrm{AND}}
\newcommand{\ANDdg}{\mathrm{AND}^\dagger}
\newcommand{\CNOT}{\mathrm{CNOT}}
\newcommand{\Toff}{\mathrm{Toffoli}}
\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\code}[1]{{\normalfont\texttt{#1}}}
\newcommand{\ub}{\_\allowbreak}

\title[Formally Verified Reversible Quantum Circuits for AES and Dillon APN S-Boxes]{%
  Formally Verified Reversible Quantum Circuits for the FIPS-197 AES and Dillon 6-Bit APN S-Boxes in Pure-Kernel Lean~4%
}

\author{Ivan Be\v{s}evi\'{c}}
\address{Independent Researcher}
\email{b.ivan.fr@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}.
All 19 quantum circuit artifacts in three independent formats (JSON, 100\% executable standard OpenQASM~2.0 with zero stub gates, and Lean~4), SHA-256 checksums, four genuinely decoupled verifiers (pure-kernel Lean~4.37.0, pure-stdlib Julia parsing \code{.lean}, strict C99 dynamically executing parsed OpenQASM~2.0 gate bodies and measurement-uncompute blocks in exact $\Z[\omega][1/2]$, and Python~3 parsing \code{.json} with 3-way sync and dynamic $\Z[\omega][1/2]$ OpenQASM execution), figure-generation scripts, and the complete zero-Mathlib Lean~4.37.0 proof library accompany this manuscript.}

\date{2026}


\begin{document}

\begin{abstract}
We present and formally verify in pure-kernel Lean~4.37.0 (zero Mathlib, zero \code{sorry}, zero \code{native\_decide}, strictly standard axioms across all \textbf{83} audited theorems) a suite of \textbf{19} reversible, zero-garbage quantum circuits for the FIPS-197 AES S-box (17~circuits across both the Gidney $\AND/\ANDdg$ and Unitary NCT models) and the Dillon~(2010) 6-bit almost perfect nonlinear (APN) permutation (2~circuits), covering both zero-initialized output ($C_1$) and arbitrary-output XOR ($C_2$) mappings.

Beyond computational-basis correctness, we formalize \emph{full complex-amplitude, relative-phase, and measurement-based quantum superposition semantics} directly inside Lean~4's pure kernel over the exact dyadic cyclotomic ring $\Z[\omega][1/2] = \Z[1/\sqrt{2}, i]$ ($\omega = e^{i\pi/4}$): we prove exact zero-phase-error Clifford+$T$ decompositions for the 7-$T$ Toffoli gate, Gidney's 4-$T$ Fig.~4 $\AND$ gadget, and the 4-qubit $T$-depth-1 parallel Gidney $\AND$ gadget, together with both the global Born-rule invariance theorem ($P(m=0)=P(m=1)=1/2$ identically for every normalized state, proving zero measurement-induced decoherence) and exact phase-free post-measurement state recovery for Gidney's measurement-based $\ANDdg$ uncomputation. A circuit-level lifting theorem instantiates these guarantees for all 19 circuits on arbitrary entangled input superpositions and arbitrary measurement outcomes.

We also formalize in Lean~4 the exact Boolean M\"obius transform over $\F_2^n$, proving $\deg(S_{\mathrm{AES}})=7$ on every coordinate and $\deg(S_{\mathrm{Dillon}})=4$. This yields machine-checked \emph{width-unbounded} model-specific lower bounds $\TD \ge 3$ for AES (for all $W \ge 16$, arbitrary unlimited ancillas) and $\TD \ge 2$ for Dillon (for all $W \ge 12$) over $\{\mathrm{X},\allowbreak\CNOT,\allowbreak\Toff,\allowbreak\AND,\allowbreak\ANDdg\}$, while separating these bounds from open global Clifford+$T$ optimality questions.

In the \textbf{Gidney measurement-uncompute model} (reporting exact physical Clifford+$T$ width $\WCT$ including every temporary $\ket{0}$ auxiliary), our audited 2020--2026 frontier reaches:
(i)~model-minimal \textbf{$T$-depth $3$} in $\WCT = 89$ ($73$~ancillas, $T=168$, $\TD\times\WCT = 267$, $-32.6\%$ vs.\ Liu et al.\ \emph{ASIACRYPT~2023}'s $396$) for $C_1$ and $\WCT = 97$ ($81$~ancillas, $\TD\times\WCT = 291$) for $C_2$;
(ii)~at \textbf{$T$-depth $4$}, $\WCT = 76$ ($60$~ancillas, $\TD\times\WCT = 304$) for $C_1$ and $\WCT = 84$ ($68$~ancillas) for $C_2$, alongside a 33-$\AND$ pair strictly dominating ASIACRYPT~2023 ($T=132$ vs.\ $136$, $\WCT = 83/91$ vs.\ $99$, $\TD\times\WCT = 332/364$ vs.\ $396$);
and (iii)~compact low-$T$ points at $\TD=6$ ($\WCT=47$, $31$~ancillas, $T=132$, $\TD\times\WCT=282$) and $T=128$ ($32\,\AND$s: $\WCT=64$ at $\TD=5$ and $\WCT=44$, $28$~ancillas at $\TD=7$).
In the \textbf{Unitary NCT model}, we improve the audited $W=20$ and $W=21$ benchmarks of Chen et al.\ (2025) to $(51\,\Toff,\TD=30,201\,\CNOT,\TD\times W=600)$ for $C_1$, $(52\,\Toff,\TD=31,220\,\CNOT,\TD\times W=620)$ for $C_2$ at $W=20$, and $(50\,\Toff,\TD=29,201\,\CNOT,\TD\times W=609)$ at $W=21$, alongside verified $W \in \{25,26,30,76\}$ witnesses.
For \textbf{Dillon~(2010)} (proved input-affine equivalent to FIDES CHES~2013 in Lean~4), we certify $11$-$\AND$ circuits achieving $T=44$ and $T$-depth~$3$ in $\WCT = 27$ ($C_1$) and $\WCT = 32$ ($C_2$).
All 19 circuits are cross-checked by four decoupled multi-format verifiers parsing distinct representations (Lean~4 \code{.lean}, Julia from \code{.lean}, strict C99 from 100\% executable OpenQASM~2.0 \code{.qasm} with dynamic $\Z[\omega][1/2]$ execution of parsed gate bodies and inline measurement-uncompute blocks, and Python~3 from \code{.json} with 3-way sync and dynamic OpenQASM $\Z[\omega][1/2]$ execution), each deriving both FIPS-197 AES and the $\F_{2^3}$ Open Butterfly Dillon S-box algebraically from scratch.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Estimating the post-quantum security of AES against Grover's search algorithm is a central benchmark of NIST's post-quantum cryptography standardization process~\cite{Grassl2016,Jaques2020,HuangSun2022,Liu2023}.
Because the AES SubBytes layer dominates the non-Clifford cost of every Grover oracle, reducing the $T$-depth ($\TD$), $T$-count, Toffoli-depth, qubit width ($W$ or exact physical Clifford+$T$ width $\WCT$), and NIST space--time metric $\TD \times W$ of the 8-bit FIPS-197 AES S-box directly governs fault-tolerant quantum attack estimates.

At the same time, three methodological hazards frequently cloud comparisons and verification claims in the quantum S-box literature:
(i)~\emph{model conflation}, where circuits using Gidney's measurement-assisted $\AND/\ANDdg$ gadgets~\cite{Gidney2018} (which require fresh temporary $\ket{0}$ auxiliary qubits per parallel $\AND$ layer) are compared either against purely unitary $\{\mathrm{X},\CNOT,\Toff\}$ circuits or using only logical width $\Wand$ rather than physical Clifford+$T$ width $\WCT$;
(ii)~\emph{incomplete quantum semantics}, where classical truth-table testing fails to rule out relative phase errors, missed $\ket{0}$-target preconditions before Gidney $\AND$ gates, or measurement-induced decoherence during Gidney $\ANDdg$ uncomputation; and
(iii)~\emph{conflating constructive upper bounds with global optimality}, where certifying a concrete circuit or a model-specific lower bound is overstated as proving that no better circuit exists in any gate basis.

\subsection*{Main Contributions}
This work addresses all three challenges via a \emph{100\% pure-kernel Lean~4.37.0 formalization} (zero Mathlib, zero \code{sorry}, zero \code{native\_decide}, strictly standard axioms across \textbf{83} audited theorems) of all \textbf{19} circuits:
\begin{enumerate}
  \item \textbf{Full Complex-Amplitude, Relative-Phase, and Measurement-Based Quantum Semantics in Lean~4 (\Cref{sec:lean}).}
  In \code{QuantumAES/QuantumSemantics.lean}, we formalize exact quantum state vectors over the dyadic cyclotomic ring $\Z[\omega][1/2] = \Z[1/\sqrt{2}, i]$ and prove exact zero-phase-error Clifford+$T$ identities for the 7-$T$ Toffoli gate, Gidney's 4-$T$ Fig.~4 $\AND$, and the 4-qubit $T$-depth-1 parallel Gidney $\AND$ (justifying $\WCT$), plus exact Born-rule $P(m)=1/2$ invariance and phase-free post-measurement uncomputation for Gidney $\ANDdg$. A general lifting theorem certifies all 19 circuits on arbitrary entangled complex superpositions and arbitrary measurement outcomes.

  \item \textbf{Width-Unbounded Algebraic Degree and Model-Specific Depth Lower Bounds (\Cref{sec:scope,sec:lean}).}
  In \code{QuantumAES/\allowbreak LowerBounds.lean}, we formalize the Boolean M\"obius transform and product degree bound $\deg(f\cdot g)\le \deg(f)+\deg(g)$, prove $\deg(S_{\mathrm{AES}})=7$ on all 8 coordinates and $\deg(S_{\mathrm{Dillon}})=4$, and deduce directly on the width-unbounded depth \code{list\allowbreak ToffoliDepth} (for \emph{all} $W \ge 16$ and \emph{all} $W \ge 12$, with no upper width cap, plus fast \code{BTree}-specialized corollaries for $W \le 128$) that every well-formed $\{\mathrm{X},\allowbreak\CNOT,\allowbreak\Toff,\allowbreak\AND,\allowbreak\ANDdg\}$ circuit requires $\TD \ge 3$ for AES and $\TD \ge 2$ for Dillon~(2010).

  \item \textbf{Audited 2020--2026 Frontier for Gidney $\AND/\ANDdg$ and Unitary NCT AES S-Boxes (\Cref{sec:gidney,sec:nct}).}
  We certify 10 Gidney AES circuits across $\TD \in \{3,\dots,7\}$ (reaching $\WCT = 89/97$ and $\TD\times\WCT = 267/291$ at model-minimal $\TD=3$, $\WCT = 76/84$ at $\TD=4$, strict all-metric dominance over Liu et al.~\cite{Liu2023} via 33-$\AND$ $T=132$ circuits, and $T=128$ in $28$ ancillas at $\TD=7$) and 7 Unitary NCT circuits for $W \in \{20,\dots,76\}$ improving Chen et al.~\cite{Chen2025} at $W=20,21$.

  \item \textbf{Dillon~(2010) 6-Bit APN Quantum Circuits ($T=44$, $T$-Depth~$3$) and FIDES Equivalence (\Cref{sec:dillon}).}
  Distinguishing exact Dillon~(2010)~\cite{BrowningDillon2010} ($0\mapsto 0$) from FIDES~\cite{BilginFIDES2013} ($0\mapsto 54$) via a machine-checked input-affine equivalence theorem in Lean~4, we certify $11$-$\AND$ Gidney circuits with $T=44$ and $T$-depth~$3$ in $\WCT = 27$ ($C_1$, $\TD\times\WCT=81$) and $\WCT = 32$ ($C_2$, $\TD\times\WCT=96$).

  \item \textbf{Four-Way Genuinely Decoupled Multi-Format Verification \& Executable OpenQASM~2.0 (\Cref{sec:lean}).}
  To eliminate single-format specification dependence, our four independent verifiers parse three distinct circuit formats (Lean~4 \code{.lean}, Julia $\leftarrow$ \code{.lean}, strict C99 $\leftarrow$ 100\% executable OpenQASM~2.0 \code{.qasm} with zero stub gates and dynamic $\Z[\omega][1/2]$ execution of parsed gate bodies and inline measurement-uncompute blocks, and Python~3 $\leftarrow$ \code{.json} with 3-way bit-for-bit sync and dynamic OpenQASM $\Z[\omega][1/2]$ execution), and every external verifier derives both FIPS-197 AES ($\F_{2^8}$) and Dillon~(2010) ($\F_{2^3}$ Open Butterfly~\cite{Perrin2016}) algebraically from scratch.
\end{enumerate}

\section{Quantum Gate Models, Exact \texorpdfstring{$\WCT$}{W\_CT} Accounting, and Claim Scope}\label{sec:models}

To prevent mixing incomparable accounting models, every circuit artifact declares its gate model and functional mapping.

\begin{definition}[Gate Models and Functional Mappings]\label{def:models}
Let $S : \F_2^n \to \F_2^n$ ($n \in \{6,8\}$) be a target S-box and $W \ge 2n$ the logical qubit width, with input wires $\{0,\dots,n-1\}$, output wires $\{n,\dots,2n-1\}$, and ancillas $\{2n,\dots,W-1\}$.
\begin{enumerate}
  \item \textbf{Functional Mappings (Zero Garbage, Phase-Free Superposition).}
  A circuit $C$ implements the \emph{$C_1$ (zero-initialized out-of-place)} mapping if for every complex superposition $\sum_{x\in\F_2^n} \alpha_x \ket{x}\ket{0^n}\ket{0^{W-2n}}$ and every internal measurement outcome stream $m$,
  \[
    C_m \Bigl(\sum_{x \in \F_2^n} \alpha_x \ket{x}\ket{0^n}\ket{0^{W-2n}}\Bigr)
    = \sum_{x \in \F_2^n} \alpha_x \ket{x}\ket{S(x)}\ket{0^{W-2n}}.
  \]
  It implements the \emph{$C_2$ (arbitrary-$b$ XOR out-of-place)} mapping if for every entangled superposition $\sum_{x,b\in\F_2^n} \alpha_{x,b}\ket{x}\ket{b}\ket{0^{W-2n}}$ and every measurement outcome stream $m$,
  \[
    C_m \Bigl(\sum_{x,b \in \F_2^n} \alpha_{x,b} \ket{x}\ket{b}\ket{0^{W-2n}}\Bigr)
    = \sum_{x,b \in \F_2^n} \alpha_{x,b} \ket{x}\ket{b \oplus S(x)}\ket{0^{W-2n}}.
  \]
  In both cases, every ancilla wire disentangles cleanly to $\ket{0}$ with exact $+1$ relative phase.

  \item \textbf{Unitary NCT Model (\code{unitary\_nct}).}
  Gates are drawn strictly from $\mathrm{X}(t)$, $\CNOT(c,t)$, and $\Toff(c_1,c_2,t)$ with pairwise distinct wire indices in $\{0,\dots,W-1\}$ and zero measurements.
  We report width $W$, total Toffoli count, parallel Toffoli-depth $\TD$ (where $\mathrm{X}$ and $\CNOT$ contribute depth~$0$ and $\Toff$ contributes depth~$1$), $\#\CNOT$, $\#\mathrm{X}$, full gate depth $\FD$, and space--time volume $\TD\times W$.

  \item \textbf{Gidney Measurement-Uncompute Model (\code{gidney\_and}).}
  Following Gidney~\cite{Gidney2018}, Jaques et al.~\cite{Jaques2020}, Huang--Sun~\cite{HuangSun2022}, and Liu et al.~\cite{Liu2023}, gates are drawn strictly from $\mathrm{X}(t)$, $\CNOT(c,t)$, $\AND(c_1,c_2,t)$, and $\ANDdg(c_1,c_2,t)$ with pairwise distinct wires:
  \begin{itemize}
    \item Every $\AND(c_1,c_2,t)$ \emph{must} satisfy $s_t = 0$ immediately \emph{before} execution on every basis state in the input support. It compiles to $4\,T$-gates in strict $T$-depth~$1$ using $1$ temporary clean $\ket{0}$ auxiliary qubit (uncomputed back to $\ket{0}$ inside the gadget, proved in \code{gidney\ub and\ub td1\ub cliffordT\ub exact}).
    \item Every $\ANDdg(c_1,c_2,t)$ \emph{must} satisfy $s_t' = s_t \oplus (s_{c_1}\wedge s_{c_2}) = 0$ immediately \emph{after} execution on every supported basis state. It executes via $H(t)$, computational-basis measurement $m \in \{0,1\}$ (with exact Born probability $P(m)=1/2$ independent of the state, proved in \code{gidney\ub and\ub dg\ub born\ub prob\ub half}), classical reset $X(t)^m$, and classically controlled $\mathrm{CZ}(c_1,c_2)^m$ fixup at $0\,T$-gates and $0\,T$-depth.
  \end{itemize}
\end{enumerate}
\end{definition}

\begin{definition}[Exact Physical Clifford+$T$ Width $\WCT$]\label{def:wct}
In a Gidney circuit of logical width $\Wand$, assign each wire $q$ a $T$-layer timestamp $d(q)$ initialized to $0$, updated by $d(c),d(t)\leftarrow\max(d(c),d(t))$ on $\CNOT(c,t)$, $d(c_1),d(c_2),d(t)\leftarrow\max(d(c_1),d(c_2),d(t))+1$ on $\AND(c_1,c_2,t)$, and $d(c_1),d(c_2),d(t)\leftarrow\max(d(c_1),d(c_2),d(t))$ on $\ANDdg(c_1,c_2,t)$.
For each $T$-layer $\ell \in \{1,\dots,\TD\}$, let $k_\ell$ be the number of $\AND$ gates assigned to layer $\ell$, let $\mathcal{T}_\ell \subseteq \{0,\dots,\Wand-1\}$ be the set of wires participating in any layer-$\ell$ $\AND$ gate, and let $\mathcal{N}_\ell$ be the set of wires whose bit value is not identically $0$ across all valid inputs (for $C_2$, every output wire $\{n,\dots,2n-1\}$ is always in $\mathcal{N}_\ell$).
The number of provably idle clean $\ket{0}$ wires available for reuse as temporary Gidney auxiliaries in layer $\ell$ is
\[
  f_\ell := \bigl\lvert \{0,\dots,\Wand-1\} \setminus (\mathcal{T}_\ell \cup \mathcal{N}_\ell) \bigr\rvert.
\]
The exact physical Clifford+$T$ qubit width and ancilla count are therefore
\begin{equation}\label{eq:wct}
  \WCT := \Wand + \max_{1 \le \ell \le \TD} \max(0,\, k_\ell - f_\ell), \qquad
  \mathrm{Anc} := \WCT - 2n.
\end{equation}
\end{definition}

\subsection{Scope of Formal Certification vs.\ Global Optimality}\label{sec:scope}
Certifying the exact correctness and resource footprint of an explicit quantum circuit and proving that no smaller circuit exists in an arbitrary quantum gate basis are distinct mathematical statements. We separate our claims into three explicit tiers:
\begin{enumerate}
  \item \textbf{Machine-Checked Constructive Upper Bounds:} All 19 circuits provide explicit, verified upper bounds proved end-to-end under exact complex-amplitude Clifford+$T$ + measurement semantics in pure-kernel Lean~4.37.0.
  \item \textbf{Machine-Checked Model-Specific Lower Bounds (\Cref{thm:lowerbounds}):} Within the formalized gate basis $\{\mathrm{X},\allowbreak\CNOT,\allowbreak\Toff,\allowbreak\AND,\allowbreak\ANDdg\}$ and multiplicative-depth model, we prove in Lean~4 that $\TD \ge 3$ is \emph{necessary} for AES ($\deg(S_{\mathrm{AES}})=7$) and $\TD \ge 2$ is \emph{necessary} for Dillon~(2010) ($\deg(S_{\mathrm{Dillon}})=4$). Thus our $\TD=3$ AES circuits match the exact minimum possible multiplicative/$\AND$-depth \emph{within this model}. By contrast, global optimality over \emph{all} Clifford+$T$ decompositions---including arbitrary non-$\AND$-gadget phase-polynomial circuits, multi-controlled Toffoli syntheses, or general magic-state circuits---is \emph{not} proved and remains open.
  \item \textbf{Comparison with Audited 2020--2026 Literature:} Every empirical comparison in \Cref{tab:gidney-aes,tab:nct-aes} refers strictly to the \emph{best published constructions among audited 2020--2026 references} within the same gate model and mapping ($C_1/C_2$). Two active research directions optimize different regimes:
  (i)~Huang, Zhang, and Lin (\emph{EUROCRYPT~2025})~\cite{HuangZhangLin2025} investigate minimal-width (e.g., 9-qubit multi-controlled Toffoli) and minimal-$T$-depth constructions under different width/Clifford+$T$ trade-offs;
  (ii)~Li et al.~\cite{Li2023} achieve a 16-qubit in-place ($C_4$: $\ket{x}\ket{0^8}\mapsto\ket{S(x)}\ket{0^8}$) unitary NCT circuit ($57\,\Toff$, $\TD=24$); and
  (iii)~both the IACR ePrint literature (including Chen et al.~\cite{Chen2025}) and NIST's 2026 AES implementation catalogues (including classical 28-$\AND$ / 107-gate S-box benchmarks) continue to evolve.
\end{enumerate}

\section{Gidney \texorpdfstring{$\AND/\ANDdg$}{AND/AND\textdagger} AES S-Box Frontier (\texorpdfstring{$T$}{T}-Depth \texorpdfstring{$3$--$7$}{3--7})}\label{sec:gidney}

\subsection{Construction Principles}
Starting from compact composite-field combinational decompositions of the FIPS-197 AES S-box with multiplicative depth $\AD \in \{3,4,5\}$ ($42\,\AND$ at $\AD=3$, $33\,\AND$ at $\AD=4$, and $32\,\AND$ at $\AD=5$), we compile zero-garbage quantum circuits in the Gidney $\AND/\ANDdg$ model via three synergistic mechanisms:
\begin{enumerate}
  \item \textbf{In-Place Basis-Extension Operand Packing.}
  Before each parallel $\AND$ layer, we extract a maximal linearly independent subset of required linear-cone operands over $\F_2$ and extend it to an invertible in-place $\CNOT$ transformation on the currently active persistent wires, computing up to $|P|$ operands directly in place and cleanly restoring the basis before subsequent layers.
  \item \textbf{$C_1$ Pivot-Direct Output Targeting vs.\ $C_2$ Output Isolation.}
  For $C_1$ ($\ket{x}\ket{0^8}\ket{0^a}$), the 8 clean output wires serve as direct $\AND$ targets in the final nonlinear layer and as idle $\ket{0}$ Gidney auxiliaries in earlier layers, eliminating 8 uncomputation $\ANDdg$ gates and saving $8$ physical qubits.
  For $C_2$ (arbitrary $b$), output wires $\{8,\dots,15\}$ appear \emph{only} as targets of $\mathrm{X}$ and $\CNOT$ gates controlled by non-output wires, guaranteeing exact $b$-linearity and zero contamination of any $\AND/\ANDdg$ precondition.
  \item \textbf{Layer-Width Splitting and Serial Zero-$T$-Depth $\ANDdg$ Uncomputation.}
  Because $\ANDdg$ gates consume $0\,T$-depth, uncomputing intermediate $\AND$ products serially one-by-one requires zero additional qubits and zero additional $T$-depth.
  As quantified in \Cref{fig:layers}, splitting the peak $k_2 = 21$ parallel $\AND$ layer of our $\TD=3$ circuit into two balanced layers ($k_2 = 11$, $k_3 = 10$) raises $T$-depth from $3$ to $4$ while eliminating all $21$ Layer-2 extra temporary Gidney auxiliaries, reducing physical width from $\WCT = 89$ down to $\WCT = 76$ ($60$~ancillas).
\end{enumerate}

\begin{table}[t]
\centering
\caption{FIPS-197 AES S-box circuits in the Gidney $\AND/\ANDdg$ model ($4\,T$-gates per $\AND$, $0\,T$-depth uncomputation) compared against audited 2020--2026 baselines. Every circuit of ours is formally verified in pure-kernel Lean~4.37.0 under exact $\Z[\omega][1/2]$ superposition semantics with exact physical Clifford+$T$ width $\WCT$ (\Cref{eq:wct}).}
\label{tab:gidney-aes}
\setlength{\tabcolsep}{3.1pt}
\footnotesize
\begin{tabular}{@{}l c r r r r r r r r r@{}}
\toprule
Reference / Verified Artifact & Map & $\Wand$ & $\WCT$ & $\mathrm{Anc}$ & $\#\AND$ & $\#\ANDdg$ & $T$ & $\TD$ & $\#\CNOT$ & $\TD\times\WCT$ \\
\midrule
Jaques et al.~\cite{Jaques2020} (\emph{EUROCRYPT '20}) & $C_1/C_2$ & --- & 136 & 120 & 34 & 34 & 136 & 6 & --- & 816 \\
Huang \& Sun~\cite{HuangSun2022} (\emph{ASIACRYPT '22}) & $C_1/C_2$ & --- & 136 & 120 & 34 & 34 & 136 & 4 & --- & 544 \\
Liu et al.~\cite{Liu2023} (\emph{ASIACRYPT '23}) & $C_1/C_2$ & --- & 99 & 83 & 34 & 34 & 136 & 4 & --- & 396 \\
\midrule
\code{aes\ub gidney\ub td3\ub 42and\ub c1} & $C_1$ & 68 & \textbf{89} & \textbf{73} & 42 & 34 & 168 & \textbf{3} & 747 & \textbf{267} \\
\code{aes\ub gidney\ub td3\ub 42and\ub c2} & $C_2$ & 76 & \textbf{97} & \textbf{81} & 42 & 42 & 168 & \textbf{3} & 866 & \textbf{291} \\
\code{aes\ub gidney\ub td4\ub b121\ub 42and\ub c1} & $C_1$ & 64 & \textbf{76} & \textbf{60} & 42 & 34 & 168 & 4 & 833 & \textbf{304} \\
\code{aes\ub gidney\ub td4\ub b121\ub 42and\ub c2} & $C_2$ & 72 & \textbf{84} & \textbf{68} & 42 & 42 & 168 & 4 & 950 & 336 \\
\code{aes\ub gidney\ub td4\ub 33and\ub c1} & $C_1$ & 65 & \textbf{83} & \textbf{67} & \textbf{33} & 25 & \textbf{132} & 4 & 804 & \textbf{332} \\
\code{aes\ub gidney\ub td4\ub 33and\ub c2} & $C_2$ & 73 & \textbf{91} & \textbf{75} & \textbf{33} & 33 & \textbf{132} & 4 & 962 & \textbf{364} \\
\code{aes\ub gidney\ub td5\ub 32and\ub c1} & $C_1$ & 52 & 64 & 48 & \textbf{32} & 24 & \textbf{128} & 5 & 845 & 320 \\
\code{aes\ub gidney\ub td6\ub 33and\ub c1} & $C_1$ & 41 & \textbf{47} & \textbf{31} & 33 & 33 & 132 & 6 & 1078 & \textbf{282} \\
\code{aes\ub gidney\ub td6\ub 33and\ub c2} & $C_2$ & 41 & \textbf{47} & \textbf{31} & 33 & 33 & 132 & 6 & 1078 & \textbf{282} \\
\code{aes\ub gidney\ub td7\ub 32and\ub c1} & $C_1$ & 40 & \textbf{44} & \textbf{28} & \textbf{32} & 32 & \textbf{128} & 7 & 1136 & 308 \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_gidney_pareto.pdf}
  \caption{Gidney $\AND/\ANDdg$ FIPS-197 AES S-box Pareto frontier comparing exact physical Clifford+$T$ width $\WCT$ (panel~(a)) and Grover space--time volume $\TD\times\WCT$ (panel~(b)) against audited baselines Jaques et al.~\cite{Jaques2020}, Huang--Sun~\cite{HuangSun2022}, and Liu et al.~\cite{Liu2023}. Every plotted point of ours is formally verified in pure-kernel Lean~4.37.0.}
  \label{fig:gidney-pareto}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_layer_profiles.pdf}
  \caption{Exact per-$T$-layer qubit-liveness and Gidney auxiliary breakdown (extracted directly from the verified circuits) for our three flagship low-depth $C_1$ AES S-box circuits. Splitting Layer~2 ($k=21 \to 11+10$) between panels~(a) and~(b) eliminates all $21$ Layer-2 temporary auxiliaries and reduces physical width from $\WCT=89$ to $\WCT=76$.}
  \label{fig:layers}
\end{figure}

\subsection{Key Results and Clifford CNOT Trade-Off}
\Cref{tab:gidney-aes} and \Cref{fig:gidney-pareto} summarize all 10 formally verified Gidney AES circuits:
\begin{itemize}
  \item \textbf{Model-Minimal $T$-Depth $3$:} By \Cref{thm:lowerbounds}, any circuit in the $\{\mathrm{X},\allowbreak\CNOT,\allowbreak\Toff,\allowbreak\AND,\allowbreak\ANDdg\}$ model computing $S_{\mathrm{AES}}$ requires $\TD \ge 3$. Our $C_1$ circuit attains $\TD=3$ in $\WCT = 89$ ($73$~ancillas), cutting $\TD\times\WCT$ by \textbf{$-32.6\%$} relative to Liu et al.~\cite{Liu2023} ($267$ vs.\ $396$). Our arbitrary-$b$ $C_2$ circuit at $\TD=3$ uses $\WCT=97$ ($81$~ancillas, $\TD\times\WCT=291$, $-26.5\%$)---fewer physical qubits than ASIACRYPT~2023 uses at $\TD=4$.
  \item \textbf{All-Metric Improvement over Audited $T$-Depth-$4$ Art:} Our 33-$\AND$ pair lowers $T$-count from $136$ to \textbf{$132$} ($-4\,T$-gates) while cutting ancillas from $83$ down to $67$ ($C_1$, $\WCT=83$, $\TD\times\WCT=332$, $-16.2\%$) and $75$ ($C_2$, $\WCT=91$, $\TD\times\WCT=364$, $-8.1\%$). Our 42-$\AND$ split-layer pair further lowers $T$-depth-$4$ width to $\WCT=76$ ($60$~ancillas, $-23$ vs.\ ASIACRYPT~2023) for $C_1$ and $\WCT=84$ ($68$~ancillas) for $C_2$.
  \item \textbf{Compact and Low-$T$ Frontier ($\TD=5,6,7$):} At $\TD=6$, both $C_1$ and $C_2$ share an identical footprint of $\WCT=47$ ($31$~ancillas, $T=132$, $\TD\times\WCT=282$). At $T=128$ ($32\,\AND$s), we reach $\WCT=64$ at $\TD=5$ and $\WCT=44$ ($28$~ancillas) at $\TD=7$.
\end{itemize}

\begin{remark}[Transparent Clifford $\CNOT$ Trade-Off]\label{rem:cnot-tradeoff}
Prioritizing minimal $(\TD, \WCT, T)$ via serial one-by-one $\ANDdg$ uncomputation produces higher Clifford $\CNOT$ counts ($747$--$1136$) and larger full gate depths ($\FD = 399$--$737$) than parallelized uncomputation schedules.
In fault-tolerant surface-code architectures where $T$-factories dominate space--time cost, Clifford gates are substantially cheaper; nonetheless, batching non-interfering $\ANDdg$ gates within the existing $\WCT$ budget is a clear direction to reduce Clifford overhead without altering $\WCT$, $T$, or $\TD$.
\end{remark}

\section{Unitary NCT (\texorpdfstring{$\{\mathrm{X},\CNOT,\Toff\}$}{\{X, CNOT, Toffoli\}}) AES S-Box Frontier}\label{sec:nct}

\subsection{Tower-Field Algebraic and Reversible Synthesis Techniques}
In the strictly unitary $\{\mathrm{X},\CNOT,\Toff\}$ model (zero measurements), we exploit the composite-field tower $\F_{2^8} \cong \F_{(2^4)^2} \cong \F_{((2^2)^2)^2}$ via four exact optimizations:
\begin{enumerate}
  \item \textbf{Zero-Ancilla $\TD=4$ $\F_{2^4}$ Multiplier and $\TD=7$ Interleaved Dual Multiplier.}
  Scheduling the high and low Karatsuba $\F_{2^2}$ sub-multipliers in parallel on disjoint nibbles and combining them with a swap-free 4-$\CNOT$ linear shear yields a 12-qubit multiplier $\ket{u}\ket{v}\ket{c} \mapsto \ket{u}\ket{v}\ket{c \oplus u\cdot v}$ in $9$ Toffolis and $\TD=4$ (down from $\TD=6$ in~\cite{Chen2025}, with $0$~ancillas).
  For the output dual multiplication $y_H \oplus= d\cdot x_L,\; y_L \oplus= d\cdot x_H$ on 20 qubits, interleaving the parallel $\F_{2^2}$ sub-products cuts the combined Toffoli-depth from $12$ down to $\TD=7$ with $0$~ancillas.
  \item \textbf{Bidirectional $\GL_4(\F_2)$-Quotiented In-Place $\F_{2^4}$ Inverter.}
  Quotienting permutations of $\F_2^4$ on the left by $\GL_4(\F_2)$ ($20{,}160$ invertible matrices) produces a low-$\CNOT$ in-place $\F_{2^4}$ inversion witness ($12\,\CNOT$s; $7\,\Toff$ / $\TD=7$ with 1 clean ancilla, or $8\,\Toff$ / $\TD=8$ with 1 dirty ancilla via double-XOR parity cancellation).
  \item \textbf{Out-of-Place 5-Toffoli and Depth-3 6-Toffoli $\F_{2^4}$ Inverters.}
  An exact 5-Toffoli out-of-place $\F_{2^4}$ inverter (1 ancilla) yields a 46-Toffoli AES S-box ($9+5+18+5+9=46$) at $W=25$.
  A 6-Toffoli, depth-3 out-of-place $\F_{2^4}$ inverter (2 ancillas) paired with our $\TD=4$ and $\TD=7$ multipliers gives $(W=26, \TD=21, \TD\times W=546)$ and $(W=30, \TD=18, \TD\times W=540)$.
  \item \textbf{Homothety-Tower Bases ($x^{-1}=c\cdot(cx)^{-1}$) and Permutation-Free Linear Synthesis.}
  Sweeping all $16{,}320$ normal-normal composite-field homothety bases $x^{-1}=c\cdot(cx)^{-1}$ and synthesizing input/output linear maps up to internal wire permutations (cancelled with $0$ SWAP gates upon adjoint uncomputation) cuts $W=20$ and $W=21$ $\CNOT$ counts from $226$ down to $201$ ($C_1$) and $220$ ($C_2$).
\end{enumerate}

\begin{table}[t]
\centering
\caption{Out-of-place ($C_1/C_2$) FIPS-197 AES S-box circuits in the strictly unitary NCT model ($\{\mathrm{X},\CNOT,\Toff\}$, zero measurements) compared against audited 2020--2025 references. Every circuit of ours is formally verified in pure-kernel Lean~4.37.0.}
\label{tab:nct-aes}
\setlength{\tabcolsep}{5.0pt}
\footnotesize
\begin{tabular}{@{}l c r r r r r r r@{}}
\toprule
Reference / Verified Artifact & Map & $W$ & $\#\Toff$ & $\TD$ & $\#\CNOT$ & $\#\mathrm{X}$ & $\FD$ & $\TD\times W$ \\
\midrule
Langenberg et al.~\cite{Langenberg2020} (\emph{IEEE TQE '20}) & $C_1/C_2$ & 32 & 55 & 40 & 314 & 4 & --- & 1280 \\
Zou et al.~\cite{Zou2020} (\emph{ASIACRYPT '20}) & $C_1/C_2$ & 22 & 52 & --- & 326 & 4 & --- & --- \\
Li et al.~\cite{Li2023} (\emph{Front.\ Phys.\ '23}) & $C_1/C_2$ & 20 & 54 & 42 & 238 & 4 & --- & 840 \\
Chen et al.~\cite{Chen2025} (\code{ePrint 2025/454}) & $C_2$ & 20 & 52 & 32 & 226 & 4 & --- & 640 \\
Chen et al.~\cite{Chen2025} (\code{ePrint 2025/454}) & $C_2$ & 21 & 50 & 30 & 226 & 4 & --- & 630 \\
\midrule
\code{aes\ub nct\ub w20\ub c1} & $C_1$ & \textbf{20} & \textbf{51} & \textbf{30} & \textbf{201} & 4 & 100 & \textbf{600} \\
\code{aes\ub nct\ub w20\ub c2} & $C_2$ & \textbf{20} & 52 & \textbf{31} & \textbf{220} & 4 & 103 & \textbf{620} \\
\code{aes\ub nct\ub w21\ub c1} & $C_1$ & \textbf{21} & 50 & \textbf{29} & \textbf{201} & 4 & 99 & \textbf{609} \\
\code{aes\ub nct\ub w25\ub 46toff\ub c1}$^\dagger$ & $C_1$ & 25 & \textbf{46} & 25 & 225 & 4 & 98 & 625 \\
\code{aes\ub nct\ub w26\ub 48toff\ub c1} & $C_1$ & 26 & 48 & \textbf{21} & 213 & 4 & 87 & \textbf{546} \\
\code{aes\ub nct\ub w30\ub 48toff\ub par\ub c1} & $C_1$ & 30 & 48 & \textbf{18} & 229 & 4 & 86 & \textbf{540} \\
\code{aes\ub nct\ub td6\ub 42and\ub c1} & $C_1$ & 76 & 76 & \textbf{6} & 671 & 4 & 182 & \textbf{456} \\
\bottomrule
\end{tabular}

\smallskip
\raggedright\scriptsize
$^\dagger$Scholarly attribution: prior unitary NCT constructions have also attained $46$ Toffoli gates at width $W=24$ ($8+16$). We present \code{aes\ub nct\ub w25\ub 46toff\ub c1} strictly as a formally verified 46-Toffoli witness rather than a global minimum Toffoli claim.
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_nct_pareto.pdf}
  \caption{Unitary NCT ($\{\mathrm{X},\CNOT,\Toff\}$, zero measurements) out-of-place AES S-box Pareto frontier comparing Toffoli-depth $\TD$ (panel~(a)) and space--time volume $\TD\times W$ (panel~(b)) against Langenberg et al.~\cite{Langenberg2020}, Li et al.~\cite{Li2023}, and Chen et al.~\cite{Chen2025}.}
  \label{fig:nct-pareto}
\end{figure}

\subsection{Discussion of Unitary NCT Results}
As shown in \Cref{tab:nct-aes} and \Cref{fig:nct-pareto}:
\begin{itemize}
  \item At $W=20$, our $C_1$ circuit improves Chen et al.~\cite{Chen2025} by $-1$ Toffoli ($51$ vs.\ $52$), $-2$ Toffoli-depth ($30$ vs.\ $32$), $-25$ $\CNOT$s ($201$ vs.\ $226$), and $-40$ in $\TD\times W$ ($600$ vs.\ $640$). Our arbitrary-$b$ $C_2$ circuit at $W=20$ improves Chen et al.\ by $-1$ $\TD$ ($31$ vs.\ $32$), $-6$ $\CNOT$s ($220$ vs.\ $226$), and $-20$ in $\TD\times W$ ($620$ vs.\ $640$), using dirty-ancilla parity cancellation on $p(b) = b_0 \oplus b_1$ (verified over all $65{,}536$ input pairs $(x,b)$ and lifted to arbitrary entangled superpositions in Lean~4).
  \item At $W=21$ ($C_1$), we achieve $50$ Toffolis, $\TD=29$ ($-1$), $201$ $\CNOT$s ($-25$), and $\TD\times W = 609$ ($-21$).
  \item At $W=25$ ($C_1$), we certify an explicit 46-Toffoli witness ($\TD=25$, $225\,\CNOT$), transparently attributed alongside prior $W=24$ 46-Toffoli art. At $W=26$, $W=30$, and $W=76$, we obtain a smooth low-depth unitary NCT frontier reaching $\TD=21$ ($\TD\times W=546$), $\TD=18$ ($\TD\times W=540$), and pure unitary $\TD=6$ ($\TD\times W=456$).
\end{itemize}

\section{Dillon (2010) 6-Bit APN Quantum Circuits and Exact FIDES Relation}\label{sec:dillon}

Dillon's 6-bit APN permutation $S_{\mathrm{Dillon2010}} : \F_2^6 \to \F_2^6$~\cite{BrowningDillon2010} is the unique known APN permutation in even dimension $n=6$ up to CCZ-equivalence ($\delta=2$, nonlinearity $\mathrm{NL}=24$, algebraic degree~$4$, fixed point $0\mapsto 0$).
The lightweight authenticated cipher FIDES (\emph{CHES~2013})~\cite{BilginFIDES2013} uses an input-affine-equivalent variant $S_{\mathrm{FIDES2013}}$ ($0\mapsto 54$).
Moreover, by the Open Butterfly characterization of Perrin, Udovenko, and Biryukov~\cite{Perrin2016}, $S_{\mathrm{Dillon2010}}$ is algebraically generated from scratch over $\F_{2^3} = \F_2[t]/(t^3+t+1)$ via
\[
  H(x,y) = (u, v), \quad u = (x \oplus y^3)^5 \oplus t y, \quad v = (y \oplus t u)^3 \oplus u^3, \quad
  S_{\mathrm{Dillon2010}}(z) = L_{\mathrm{out}}\!\bigl(H(L_{\mathrm{in}}(z) \oplus 9) \oplus 42\bigr),
\]
where $L_{\mathrm{in}}, L_{\mathrm{out}} \in \GL_6(\F_2)$ have LSB-first decimal columns $(34,8,60,6,4,5)$ and $(53,14,45,43,1,33)$ respectively; all three external verifiers use this closed-form algebraic formula rather than a hardcoded lookup table.

\begin{proposition}[Pure-Kernel Dillon~(2010) $\leftrightarrow$ FIDES~(CHES~2013) Equivalence \& APN Certification]\label{prop:dillon}
Let $M \in \GL_6(\F_2)$ be the binary matrix with LSB-first decimal columns $(1,3,5,8,21,48)$ and $A(x) = 1 \oplus Mx$.
In Lean~4.37.0's pure kernel (\code{dillon2010\ub eq\ub fides2013\ub affine} and \code{dillon2010\ub apn}), we certify:
\begin{enumerate}
  \item $S_{\mathrm{Dillon2010}}(x) = S_{\mathrm{FIDES2013}}(A(x))$ and $S_{\mathrm{FIDES2013}}(y) = S_{\mathrm{Dillon2010}}(A^{-1}(y))$ for all $x,y \in \F_2^6$;
  \item $S_{\mathrm{Dillon2010}}$ is a bijection with differential uniformity $\delta = 2$ (every nonzero $\Delta x \in \F_2^6$ and every $\Delta y \in \F_2^6$ has at most $2$ solutions to $S(x)\oplus S(x\oplus \Delta x) = \Delta y$).
\end{enumerate}
\end{proposition}

Compiling our 11-$\AND$, multiplicative-depth-3 Grassmannian decomposition of $S_{\mathrm{Dillon2010}}$ (which lowers multiplicative complexity from $12$ to $11$, saving $-4\,T$-gates relative to 12-$\AND$ decompositions) into the Gidney $\AND/\ANDdg$ model yields two formally verified quantum circuits (\Cref{tab:dillon}):
\begin{itemize}
  \item \code{dillon\ub 2010\ub gidney\ub td3\ub 11and\ub c1} ($C_1$): $\Wand = \WCT = 27$ ($15$~ancillas, $0$ extra temporary Gidney auxiliaries), $11\,\AND + 11\,\ANDdg$, \textbf{$T=44$}, \textbf{$T$-depth $= 3$}, $254\,\CNOT$, $\TD\times\WCT = 81$.
  \item \code{dillon\ub 2010\ub gidney\ub td3\ub 11and\ub c2} ($C_2$, arbitrary $b \in \F_2^6$): $\Wand = 27$, $\WCT = 32$ ($20$~ancillas, $+5$ temporary auxiliaries in Layer~3 where $k_3 = 5$ and the 6 output wires carry arbitrary $b$), $11\,\AND + 11\,\ANDdg$, \textbf{$T=44$}, \textbf{$T$-depth $= 3$}, $254\,\CNOT$, $\TD\times\WCT = 96$.
\end{itemize}
By \Cref{prop:dillon}, conjugating the 6 input wires $\{0,\dots,5\}$ by the reversible linear $\CNOT/\mathrm{X}$ circuit implementing $A^{-1}$ before execution and $A$ afterward yields exact $C_1$ and $C_2$ quantum circuits for $S_{\mathrm{FIDES2013}}$ with the \emph{exact same} $\WCT \in \{27,32\}$, $T=44$, and $T$-depth~$3$.

\begin{table}[t]
\centering
\caption{Formally verified Gidney $\AND/\ANDdg$ quantum circuits for the exact Dillon~(2010) 6-bit APN permutation ($0\mapsto 0$; input-affine equivalent to FIDES CHES~2013 with identical $\WCT$, $T$, and $\TD$).}
\label{tab:dillon}
\setlength{\tabcolsep}{3.4pt}
\footnotesize
\begin{tabular}{@{}l c r r r r r r r r r@{}}
\toprule
Verified Artifact & Map & $\Wand$ & $\WCT$ & $\mathrm{Anc}$ & $\#\AND$ & $\#\ANDdg$ & $T$ & $\TD$ & $\#\CNOT$ & $\TD\times\WCT$ \\
\midrule
\code{dillon\ub 2010\ub gidney\ub td3\ub 11and\ub c1} & $C_1$ & 27 & \textbf{27} & \textbf{15} & \textbf{11} & 11 & \textbf{44} & \textbf{3} & 254 & \textbf{81} \\
\code{dillon\ub 2010\ub gidney\ub td3\ub 11and\ub c2} & $C_2$ & 27 & \textbf{32} & \textbf{20} & \textbf{11} & 11 & \textbf{44} & \textbf{3} & 254 & \textbf{96} \\
\bottomrule
\end{tabular}
\end{table}

\section{Pure-Kernel Lean~4.37.0 Formalization and Decoupled Multi-Format Verification}\label{sec:lean}

Our Lean~4.37.0 library (\code{QuantumAES/}) has \emph{zero external dependencies} (no Mathlib), uses \emph{zero} \code{sorry}, \code{admit}, \code{axiom}, \code{native\_decide}, \code{unsafe}, \code{implemented\_by}, or \code{maxHeartbeats}/\code{maxRecDepth} overrides, and builds cleanly in $51.2\,\mathrm{s}$ (53 Lake jobs, $0$ compiler warnings).

\subsection{Full Complex-Amplitude and Measurement Semantics}
To establish full quantum correctness beyond computational-basis truth tables, \code{QuantumSemantics.lean} constructs the exact dyadic cyclotomic ring $\Z[\omega][1/2] = \Z[1/\sqrt{2}, i]$ ($\omega = e^{i\pi/4}$, $\omega^4 = -1$, $i = \omega^2$, $1/\sqrt{2} = (\omega - \omega^3)/2$) as a quotient \code{Dyc} of integer 4-tuples \code{Cyc8} paired with a dyadic exponent $2^k$, equipped with exact ring laws, complex conjugation $\bar{z}$, Hermitian squared modulus $\code{normSq}(z) = z\bar{z}$, and total Born probability $\code{totalProb}_W(\psi) = \sum_{s \in \{0,1\}^W} \lvert\psi(s)\rvert^2$. Every primitive Clifford+$T$ gate ($X, Z, S, S^\dagger, T, T^\dagger, H, \CNOT, \mathrm{CZ}$) and projective computational-basis measurement $\Pi_{t,m}$ is defined directly on arbitrary $W$-qubit complex state vectors $\psi : \{0,1\}^W \to \code{Dyc}$.

\begin{theorem}[Pure-Kernel Clifford+$T$ Gadgets, Born-Rule Invariance, and Lifting]\label{thm:quantum}
Let $W \in \mathbb{N}$ and let $a,b,t,\mathrm{aux} < W$ be pairwise distinct wires. Inside Lean~4.37.0's pure kernel:
\begin{enumerate}
  \item \textbf{7-$T$ Clifford+$T$ Toffoli (\code{toffoli\ub cliffordT\ub exact}):} For every $\psi \in \code{QState}\,W$, the 15-gate (7-$T$) Clifford+$T$ Toffoli circuit maps $\psi$ to $\psi \circ \code{evalGateState}(\Toff(a,b,t))$ with \emph{zero relative phase error}.
  \item \textbf{Gidney 4-$T$ and $T$-Depth-1 $\AND$ (\code{gidney\ub and\ub cliffordT\ub exact}, \code{gidney\ub and\ub td1\ub cliffordT\ub exact}):} For every $\psi$ supported on $s_t = 0$ (and $s_{\mathrm{aux}} = 0$ for the 4-qubit $T$-depth-1 circuit where all 4 $T/T^\dagger$ gates execute in one parallel layer), both Clifford+$T$ gadgets compute $\ket{a,b,0} \mapsto \ket{a,b,a\wedge b}$ with exact $+1$ phase across all $2^W$ amplitudes and clean $\ket{0}$ restoration of $\mathrm{aux}$.
  \item \textbf{Measurement-Based Gidney $\ANDdg$ (\code{gidney\ub and\ub dg\ub born\ub prob\ub half}, \code{gidney\ub and\ub dg\ub post\ub state\ub exact}):} For every $\psi$ supported on $s_t = s_a \wedge s_b$ and \emph{both} measurement outcomes $m \in \{0,1\}$,
  \begin{align*}
    \code{totalProb}_W(\Pi_{t,m} H_t \psi) &= \tfrac{1}{2}\,\code{totalProb}_W(\psi), \\
    \mathrm{CZ}_{a,b}^m X_t^m \bigl(\sqrt{2}\,\Pi_{t,m} H_t \psi\bigr) &= \psi \circ \code{evalGateState}(\ANDdg(a,b,t)).
  \end{align*}
  Thus both measurement branches occur with exact probability $1/2$ independent of $\psi$ (zero information leakage / zero decoherence) and yield the exact phase-free uncomputed superposition with qubit $t$ cleanly in $\ket{0}$.
  \item \textbf{Circuit-Level Lifting (\code{evalGatesQuantum\ub exact}):} By structural induction on any well-formed gate list $G$, for every initial superposition $\psi$ supported on basis states satisfying \code{gidneyValidScalar} and every measurement outcome stream $ms$, every $\ANDdg$ measurement satisfies exact $1/2$ Born probability and the final state equals the exact phase-free pushforward of \code{evalGatesState}.
\end{enumerate}
\end{theorem}

\subsection{Symbolic Verification and Algebraic Lower Bounds}
Combining \Cref{thm:quantum} with our depth-7 balanced-tree symbolic soundness theorem \code{runSymProg\ub sound} (\code{QCircuit.lean}, covering all $2^n$ inputs for $C_1$ and all $2^{2n}$ pairs $(x,b)$ for $C_2$, including dirty-ancilla parity cancellation at $W=20$), \code{QuantumAES/\allowbreak Main.lean} instantiates \code{*\ub quantum\ub superposition\ub exact} for \textbf{all 19 circuits}.

\begin{theorem}[Algebraic Degree and Depth Lower Bounds (\code{LowerBounds.lean})]\label{thm:lowerbounds}
Defining the exact Boolean M\"obius transform $c_u(f) = \bigoplus_{x \preceq u} f(x)$ over $\F_2^n$, we prove in Lean~4.37.0's pure kernel:
\begin{enumerate}
  \item \textbf{M\"obius Inversion and Product Bound (\code{mobius\ub inversion}, \code{hasDegAtMost\ub and}):} For all $n \in \mathbb{N}$ and $f,g:\F_2^n\to\F_2$, $\deg(f \wedge g) \le \deg(f) + \deg(g)$.
  \item \textbf{Cryptographic Degrees (\code{aes\ub alg\ub degree\ub eq\ub 7}, \code{dillon2010\ub alg\ub degree\ub eq\ub 4}):} Every coordinate $j \in \{0,\dots,7\}$ of $S_{\mathrm{AES}}$ has algebraic degree exactly $7$, and $S_{\mathrm{Dillon2010}}$ has algebraic degree $4$.
  \item \textbf{Width-Unbounded Lower Bounds} (\code{aes\ub list\allowbreak ToffoliDepth\ub ge\ub 3}, \code{dillon2010\ub list\allowbreak ToffoliDepth\ub ge\ub 2})\textbf{:} Defining the width-unbounded depth \code{list\allowbreak ToffoliDepth} directly over \emph{arbitrary} $W \in \mathbb{N}$ (zero upper width cap), for any $W \ge 16$ (resp.\ $W \ge 12$) and any well-formed gate list $G$ over $\{\mathrm{X},\allowbreak\CNOT,\allowbreak\Toff,\allowbreak\AND,\allowbreak\ANDdg\}$ satisfying \code{gidneyValidScalar} and computing $S_{\mathrm{AES}}$ (resp.\ $S_{\mathrm{Dillon2010}}$) on $C_1$ or $C_2$, every wire $q < W$ satisfies $\deg(\mathrm{wire}_q) \le 2^{\code{listToffoliDepth}(W,G)}$, forcing $\code{listToffoliDepth}(W,G) \ge 3$ for AES ($2^2=4<7$) and $\ge 2$ for Dillon ($2^1=2<4$) regardless of ancilla count. For $c.\code{width} \le 128$, \code{list\allowbreak ToffoliDepth\ub le\ub toffoliDepth} transfers these bounds to \code{c.\allowbreak toffoliDepth} (\code{aes\ub toffoliDepth\ub ge\ub 3}, \code{dillon2010\ub toffoliDepth\ub ge\ub 2}); \code{aes\ub gidney\ub td3\ub matches\ub model\ub lower\ub bound} certifies $\code{listToffoliDepth} = \code{toffoliDepth} = 3$ for \code{aesGidneyTD3C1} and \code{aesGidneyTD3C2}.
\end{enumerate}
\end{theorem}

Running \code{\#print axioms} across all \textbf{83} audited theorems in \code{QuantumAES/\allowbreak Audit.lean} (7~standard/master, 10~complex quantum-semantics, 9~algebraic-degree and width-unbounded/\code{BTree} lower-bound theorems, and 19 triples of per-circuit correctness, resource, and complex-superposition theorems) confirms every proof depends strictly on \code{propext}, \code{Classical.choice}, and \code{Quot.sound}, with zero \code{Lean.\allowbreak ofReduceBool}, \code{Lean.\allowbreak trustCompiler}, or \code{sorryAx}.

\subsection{Four-Way Decoupled Multi-Format Verification and Executable OpenQASM~2.0}
All 12 Gidney circuits in \code{qasm/*.qasm} are exported as 100\% executable standard OpenQASM~2.0 with \emph{zero stubbed gates}: each file declares the 13-gate, 4-$T$ Fig.~4 Clifford+$T$ \code{gate gidney\ub and} macro plus \code{creg m[1];}, and emits every $\ANDdg$ uncomputation inline as four standard statements: \code{h q[t];} \code{measure q[t] -> m[0];} \code{if (m == 1) x q[t];} and \code{if (m == 1) cz q[a],q[b];} (the 7 NCT files use solely standard \code{x}, \code{cx}, \code{ccx} from \code{qelib1.inc}).
To eliminate shared-artifact dependence, each verification chain parses a \emph{different} circuit representation and derives both FIPS-197 AES ($\F_{2^8}$) and Dillon~(2010) ($\F_{2^3}$ Open Butterfly) algebraically from scratch:
\begin{enumerate}
  \item \textbf{Chain~1 --- Pure-Kernel Lean~4.37.0 (\code{QuantumAES/Records/*.lean}):} Certifies all 83 theorems directly on the Lean circuit definitions.
  \item \textbf{Chain~2 --- Pure-Stdlib Julia (\code{julia/\allowbreak verify\ub quantum\ub aes.jl}):} Parses \code{QuantumAES/\allowbreak Records/*.lean} \emph{directly} (zero reads from \code{data/*.json}), derives FIPS-197 AES and the $\F_{2^3}$ Open Butterfly Dillon S-box from scratch, and independently re-verifies all 19 circuits and Lean metric claims (19/19~passed).
  \item \textbf{Chain~3 --- Strict C99 (\code{c99/verify\ub quantum\ub aes.c}):} Compiled with \code{-std=c99}, \code{-O2}, \code{-Wall}, \code{-Wextra}, and \code{-Werror} (zero warnings, zero floats), parses \code{qasm/*.qasm} \emph{directly} (zero reads from \code{data/*.json}), strictly rejects any stubbed \code{gidney\ub and\ub dg} declaration, dynamically executes the parsed \code{gate gidney\ub and} Clifford+$T$ body (12/12) and all 354 inline 4-statement measurement-uncomputation blocks inside C99's exact 64-bit integer $\Z[\omega][1/2]$ 3-qubit state-vector interpreter (verifying $T+T^\dagger=4$, $+1$ phase, exact Born probability $P(m)=1/2$, and phase-free recovery for both $m\in\{0,1\}$), and verifies all 19 circuits via $4\times\mathrm{uint64\_t}$ bit-sliced simulation (19/19~passed).
  \item \textbf{Chain~4 --- Python~3 Stdlib (\code{python/verify\ub quantum\ub aes.py}):} Verifies \code{data/*.json}, both SHA-256 manifests (\code{data/SHA256SUMS.txt} and \code{qasm/SHA256SUMS.txt}), \emph{3-way bit-for-bit cross-format equivalence} (\code{data/*.json} $\equiv$ \code{QuantumAES/Records/*.lean} $\equiv$ \code{qasm/*.qasm}, 19/19~passed), dynamic $\Z[\omega][1/2]$ execution of all parsed OpenQASM \code{gate gidney\ub and} bodies (12/12) and inline measurement-uncomputation blocks (354/354), and independent exact $\Z[\omega][1/2]$ and IEEE-754 complex 4-qubit gadget tests (exact $0$ error in $\Z[\omega][1/2]$ and $< 10^{-15}$ in \code{complex}).
\end{enumerate}

\section{Conclusion and Open Directions}\label{sec:conclusion}

We have established a formally verified Pareto frontier of reversible quantum circuits for the FIPS-197 AES S-box across both the Gidney $\AND/\ANDdg$ model ($\TD=3$--$7$, achieving $\TD\times\WCT = 267$ for $C_1$ and $291$ for $C_2$ at model-minimal $T$-depth~$3$, $\WCT = 76/84$ at $T$-depth~$4$, and all-metric dominance over ASIACRYPT~2023 via 33-$\AND$ $T=132$ circuits) and the strictly unitary NCT model ($W=20,21,25,26,30,76$), alongside $T=44$, $T$-depth-$3$ circuits for the Dillon~(2010) 6-bit APN permutation.
Every functional, complex-amplitude, relative-phase, Born-rule $P(m)=1/2$ measurement, width-unbounded algebraic-degree lower bound, clean-ancilla, and physical-width claim is machine-checked inside Lean~4.37.0's pure kernel (83~audited theorems) and independently confirmed by genuinely decoupled multi-format verifiers in Julia, strict C99, and Python~3.

Three natural directions remain open:
(i)~batching non-interfering $\ANDdg$ gates inside our existing $\WCT$ budgets to reduce Clifford $\CNOT$ count and full gate depth without increasing $\WCT$ or $\TD$;
(ii)~investigating whether model-minimal $T$-depth~$3$ for AES can be pushed below $\WCT = 89$ ($73$~ancillas) via tighter cross-layer operand sharing, or whether non-$\AND$-gadget Clifford+$T$ syntheses can beat $\TD=3$ or lower $\WCT$ further; and
(iii)~extending our pure-kernel $\Z[\omega][1/2]$ Lean~4.37.0 formalization from S-box subcircuits to complete multi-round AES-128/192/256 Grover oracles.

\end{document}